\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,left=1in,right=1in,top=0.86in,bottom=0.85in,headheight=14pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153B4A}
\definecolor{accent}{HTML}{17665F}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=ink,bookmarks=false,
 pdftitle={Weak unimodality of the binary partition numerator},
 pdfauthor={Joshua Wicoff},pdfsubject={Binary partitions and subsum polynomials}]{hyperref}
\newcommand{\pubdetails}{\footnotesize\color{ink}Open Inquiry\enspace / \enspace Preprint 1.0}
\fancypagestyle{plain}{\fancyhf{}
\fancyfoot[L]{\pubdetails}\fancyfoot[C]{\small\thepage}
\fancyfoot[R]{\footnotesize\color{ink}30 December 2026}}

\newcommand{\heading}[1]{\par\addvspace{7pt}{\large\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\entry}[2]{\par\noindent\hangindent=4.2em\hangafter=1\makebox[4.2em][l]{\textbf{[#1]}}#2\par}
\begin{document}
\thispagestyle{plain}
{\centering
{\fontsize{16.5}{20}\selectfont\bfseries\color{ink}Weak unimodality of the binary partition numerator\par}
\vspace{3pt}
{\large \href{https://orcid.org/0009-0004-8884-2305}{Joshua Wicoff}\par}
{\small\itshape Independent Researcher\quad {\normalfont\small\href{https://joshuawicoff.com/contact/}{Contact}}\par}}
\smallskip
\textbf{Abstract.} We prove weak unimodality of the full coefficient sequence of the numerator obtained by summing reciprocals of subsum polynomials over binary partitions of $n$, for every $n\ge2$. We bound each rising first difference below by the corresponding coefficient of the all-ones summand. At the next induction step, this bound specifies enough centered intervals to offset a negative contribution at odd exponents.

\heading{1. The numerator and the induction}

A binary partition of $n$ has $m_j$ parts of size $2^j$, where $j\ge0$ and $\sum_j 2^jm_j=n$. Its subsum polynomial has one factor $1+x^a$ for each part $a$, counted with multiplicity. Put

\[
D_n(x)=\prod_{j\ge0}(1+x^{2^j})^{\lfloor n/2^j\rfloor},\qquad
d_n=\deg D_n,\qquad A_n(x)=D_{\lfloor n/2\rfloor}(x^2).
\]

Clearing the denominator $D_n$ in the sum of reciprocals gives the numerator

\[
B_n(x)=\sum_{\sum_j2^jm_j=n}\ \prod_{j\ge0}
 (1+x^{2^j})^{\lfloor n/2^j\rfloor-m_j}.
\]

\textbf{Theorem.} For every $n\ge2$, the entire coefficient sequence of $B_n$, from its constant term to its leading term, is weakly increasing up to the middle and weakly decreasing thereafter.

This is Conjecture 6 of Ballantine, Beck, Feigon and Maurischat [BBFM, \S4, p. 18], with $B_n(x)$ denoting their $\operatorname{num}_{B}(n,x)$. Their Remark 6 and Proposition 4.1 give the normalization, odd-index reduction, positivity and symmetry. Chen, Ono and Zhang [COZ, \S1.2.2] state unimodality for $n>5$. Their correction concerns log-concavity, a separate question. Their Theorem 2 proves nondivisibility and coprimality.

For the normalization [COZ, Lemma 6], observe that every exponent in the product is nonnegative. For any $j$, take as many parts of size $2^j$ as possible and fill the remainder with ones. The corresponding summand omits that factor. The factors for distinct $j$ have disjoint root sets, since the roots have exact order $2^{j+1}$. Thus the summands have no nonconstant common divisor. This check is separate from coprimality of the sum with $D_n$.

Every summand is reciprocal of degree $d_n-n$, with both end coefficients one. The all-ones summand is $A_n$. Since $D_n(x)=(1+x)^n A_n(x)$, the center of $B_n$ is

\[
c_n=(d_n-n)/2=d_{\lfloor n/2\rfloor}.
\]

Extend coefficient sequences by zero. For a polynomial $F$ in $x$, write $\Delta F(k)=[x^k](1-x)F(x)$, and likewise in any other variable. We prove by strong induction that

\[
\Delta B_n(k)\ \ge\ [x^k]A_n(x)\qquad(0\le k\le c_n).\tag{1}
\]

The empty partition gives $B_0=A_0=1$. For odd $n$, removing one forced unit lowers the unit count and its floor bound together and preserves all higher floors. Adding it back is the inverse. Thus $B_n$, $A_n$ and $c_n$ agree with their predecessors. It remains to prove (1) for $n=2m$ with $m\ge1$.

\newpage

\heading{2. The two parities of a first difference}

Write $[s]_y=1+y+\cdots+y^{s-1}$ for $s\ge1$. A nonnegative symmetric unimodal sequence is a nonnegative sum of intervals with its center. Indeed, the weight of the interval starting at each position on the left half, including an integral center, is the first difference there. Summing these weights recovers the left half and reflection gives the right. Products preserve this property and add centers, since the coefficients of a product of two intervals count pairs with a given sum, rising to a plateau and falling symmetrically. These are standard facts [SWZ, Theorem 3.1], [Ek, Propositions 7--9], [BBFM, Remark 4(b)].

\textbf{Grouping the partitions.} Let $L_h$ be twice the largest power of two dividing $h\ge1$. The floors that increase at $h$ correspond exactly to the powers of two dividing it. Binary expansion therefore gives $D_h(y)/D_{h-1}(y)=[L_h]_y$. In particular each $D_h$ is a product of ordinary intervals. Set $y=x^2$. The recurrence of [BBFM, Theorem 4.7] reads

\[
B_{2m}(x)=[L_m]_y B_{2m-2}(x)+(1+x)^{2m}B_m(y).
\]

Its iteration groups partitions by the total weight $2i$ left after removal of all ones. Halving the remaining parts gives a binary partition of $i$. The unit factor has exponent $2i$, and the higher factors supply the quotient below. Thus

\[
B_{2m}(x)=\sum_{i=0}^{m}(1+x)^{2i}H_i(y),\qquad
 H_i(y)=B_i(y)\frac{D_m(y)}{D_i(y)}=B_i(y)\prod_{i<h\le m}[L_h]_y.
\]

Here $H_0=D_m$ and $H_m=B_m$. Every $i\le m$ is smaller than $2m$, so (1) and symmetry at the earlier indices imply that each $H_i$ is symmetric unimodal of degree $d_m-i$. The interval rule applies in $y$. The multiplier $[L_m]_y$ has gaps as a polynomial in $x$. Its full range is needed, from shift zero through $2(L_m-1)$, including $L_m=2m$ at powers of two and $L_m=2$ for odd $m$.

\textbf{Separating the signs.} For $i\ge1$ write $(1+x)^{2i-1}=P_i(y)+xQ_i(y)$. Use $(1-x)(1+x)^{2i}=(1-y)(1+x)^{2i-1}$ and keep the term $i=0$ separate. This gives

\[
\begin{aligned}
 \Delta B_{2m}(2r)&=[y^r]D_m+\sum_{i=1}^m\Delta(P_iH_i)(r),\\
 \Delta B_{2m}(2r+1)&=-[y^r]D_m+\sum_{i=1}^m\Delta(Q_iH_i)(r).
\end{aligned}\tag{2}
\]

Expand $(1+x)(1+y+2x)^{i-1}$. For $0\le a<i$, choose $a$ copies of $2x$. The two terms from $x^a(1+x)$ give the following components, each with weight $2^a\binom{i-1}{a}$.

\[
P_i:\ y^{\lceil a/2\rceil}(1+y)^{i-1-a},\qquad
 Q_i:\ y^{\lfloor a/2\rfloor}(1+y)^{i-1-a}.
\]

After multiplication by $H_i$, both doubled centers are $d_m-1$ for even $a$. For odd $a$ they are $d_m$ and $d_m-2$, respectively. Each component is symmetric unimodal. For doubled center $M$ its difference is nonnegative when $2r\le M+1$, including the tied central pair at equality. This holds even for a single centered interval of $H_i$ and includes positions before the support.

Thus every gain in (2) is nonnegative in its range, $2r\le d_m$ or $2r+1\le d_m$. Since $c_{2m}=d_m$, the even line proves (1) at even exponents. At odd exponents the required bound is zero. We must cover the loss $[y^r]D_m$.

\newpage

\heading{3. An interval estimate for the odd exponents}

Let $m\ge4$, $c=c_m$, so $d_m=m+2c$, and put $b=\lfloor(m-1)/2\rfloor$. For $0\le t\le c$ define

\[
S_t(y)=\sum_{j=0}^t y^{c-t+2j},\qquad
 R_t(y)=\sum_{\substack{0\le u\le t\\u\equiv t\pmod 2}}y^{c-u}[2u+1]_y.
\]

Each occupied position of $S_t$ through $c$ starts exactly one interval of $R_t$. Our main estimate is

\[
\Delta(Q_mR_t)(r)\ \ge\ [y^r](1+y)^m S_t(y)
 \qquad(2r+1\le d_m).\tag{3}
\]

\textbf{Proof of (3).} Write $z=r-c\le b$ and $N=2m-1$. Put

\[
p_j=\binom mj,\qquad q_j=[y^j]Q_m=\binom N{2j+1}.
\]

Their supports are $0\le j\le m$ and $0\le j\le m-1$, respectively. All binomial coefficients with lower index outside the row are zero. The right side of (3) sums $p_j$ at $z+t,z+t-2,\ldots,z-t$. This is at most $2^{m-1}$, the sum of one parity obtained by evaluating $(1+y)^m$ at $1$ and $-1$.

On the left, multiplying the interval indexed by $u$ by $1-y$ leaves its start at $c-u$ and a subtraction at $c+u+1$. Its contribution is

\[
q_{z+u}-q_{z-u-1}=q_s-q_{s-2u-1},\qquad s=z+u.\tag{4}
\]

Each contribution is nonnegative by the component argument in \S2, since the intervals have center $c$. We may keep just one. Write $q(j)=q_j$. This sequence increases weakly through $b$, as $2b+1$ is one of the two middle indices of row $N$.

\textbf{Before the middle.} If $z+t<0$ the right side vanishes. For $0\le z+t<b$ take $u=t$, so $s=z+t$. All nonzero terms on the right have indices between zero and $s$, hence their sum is at most $(s+1)p_s$. Expression (4) is at least $q_s-q_{s-1}$. Since $m\ge2s+3$,

\[
\frac{q_{s-1}}{q_s}
 =\frac{2s}{2m-2s}\,\frac{2s+1}{2m-2s-1}
 \le\frac{2s}{2s+2},\qquad q_s-q_{s-1}\ge\frac{q_s}{s+1}.
\]

At $s=0$ the quotient is zero by support. Split the $N$ objects into groups of sizes $m$ and $m-1$. Choosing $s$ from the first and $s+1$ from the second gives

\[
q_s\ge \binom ms\binom{m-1}{s+1}\ge p_s(s+1)^2.
\]

Indeed, the second group contains two disjoint sets of size $s+1$. Take one element from the first set and all but one from the second. This proves (3) before the middle.

\textbf{Reaching the middle.} Suppose $z+t\ge b$. The available values of $s$ descend by twos from $z+t$ to $z+(t\bmod 2)\le b+1$. They include $b$ or $b+1$. Choose the corresponding $u$. If $t=0$ only $s=b$ is possible here. If $s=b+1$, then $u\ge1$ because $z\le b$.

\newpage

\textbf{The choice $s=b$.} Expression (4) is at least $q_b-q_{b-1}$. The first entry is central and its predecessor has lower binomial index $m-3$ for even $m$ or $m-2$ for odd $m$. Thus the gain is at least

\[
C_m=\binom N{m-1}-\binom N{m-2}
 =\frac{1}{m+1}\binom{2m}{m}\ge 2^{m-1}.
\]

The last inequality follows from $C_1=1$ and $C_{m+1}/C_m=2(2m+1)/(m+2)\ge2$ for $m\ge1$.

\textbf{The choice $s=b+1$.} Now $s-2u-1\le b-2$, so (4) is at least $q_{b+1}-q_{b-2}$. For even $m$, reflection gives lower indices $m-2$ and $m-5$. The latter is negative at $m=4$, with value zero. Increasing that index to $m-3$ gives the lower bound

\[
\binom N{m-2}-\binom N{m-3}=\frac{2(m-1)}{m+2}C_m\ge C_m.
\]

For odd $m$ the reflected difference is

\[
F_m=\binom N{m-3}-\binom N{m-4}
 =\frac{6}{m+3}\binom{2m-1}{m-3}.
\]

Apply this last factorial expression on all consecutive integers $m\ge5$. Cancellation gives

\[
F_5=\frac68\binom92\ge2^4,\qquad
 \frac{F_{m+1}}{F_m}=\frac{2m(2m+1)}{(m+4)(m-2)}\ge2,
\]

since $m(2m+1)-(m+4)(m-2)=m^2-m+8>0$. Thus $F_m\ge2^{m-1}$ throughout the odd case. Either choice covers the entire parity sum and proves (3).

\heading{4. Using the smaller row}

Let $a_k=[y^k]A_m(y)$. On even positions from zero to $2c$ these coefficients are symmetric unimodal because $A_m(y)=D_{\lfloor m/2\rfloor}(y^2)$ and each $D$ is a product of intervals. The odd positions vanish. To decompose the even positions, put

\[
\alpha_t=\begin{cases}
 a_{c-t}-a_{c-t-2},&c-t\text{ even},\\
 0,&c-t\text{ odd}
 \end{cases}
 \qquad (0\le t\le c).
\]

The weights are nonnegative. We claim that

\[
\begin{aligned}
 A_m(y)&=\sum_{t=0}^c\alpha_t S_t(y),\\
 B_m(y)&=\sum_{t=0}^c\alpha_t R_t(y)
  +\sum_{k=0}^c\bigl(\Delta B_m(k)-a_k\bigr)y^k[2(c-k)+1]_y .
\end{aligned}\tag{5}
\]

In the first line the weights telescope at even positions through $c$, starting with $a_0$ at $t=c$. For odd $c$ the pair $c-1,c+1$ straddles the center. For even $c$ a central singleton is allowed. Reflect to finish.

For the second line, the starts $c-u$ in $R_t$ run once over the occupied positions of $S_t$ through $c$. All negative differences occur later. Thus the first sum for $B_m$ has ordinary difference $a_k$ through $c$. Each residual interval runs from $k$ to $2c-k$, supplying the missing difference at $k$. Reflect again.

\newpage

By (1) at index $m$, every residual weight in (5) is nonnegative. By \S2 each residual interval contributes a nonnegative difference after multiplication by $Q_m$. Thus (3) and (5) give, for $m\ge4$ and $2r+1\le d_m$,

\[
\Delta(Q_mB_m)(r)\ \ge\ [y^r](1+y)^m A_m(y)=[y^r]D_m(y).\tag{6}
\]

Since $H_m=B_m$, this cancels the loss in (2). Every other gain is nonnegative.

\heading{5. Short rows and conclusion}

\textbf{The cases $m=1,2$.} Put $u=1+x$, $v=1+x^2$ and $w=1+x^4$. The partitions of 2 and 4 give

\[
\begin{aligned}
 B_2=B_3&=v+u^2=2(1+x+x^2),\\
 B_4=B_5&=v^2w+u^2vw+u^4w+u^4v^2=vwB_2(x)+u^4B_2(x^2).
\end{aligned}
\]

Through the center the two terms of the last expression give

\[
(2,2,4,2,4)+(2,8,14,16,16)=(4,10,18,18,20).
\]

Thus the odd comparisons hold, including the tie. The even comparisons follow from (2), which uses only smaller indices.

\textbf{The case $m=3$.} Here $c=b=1$ and $A_3=1+y^2=S_1$, so only $t=1$ is needed in (5). The odd ranks have $r=0,1,2$. At $r=0$ the case before the middle applies with $s=0$ and $m=2s+3$. At $r=1$ take $s=b$ with $u=1$ in (4). The bound by $C_m$ applies. Thus (5) gives the needed comparison at both ranks.

At $r=2$ we have $z=b$. The last gain alone falls short. Keep $i=2$ as well. Since $L_3=2$, we have $H_2=(1+y)B_2(y)$ and $H_3=B_3(y)=B_2(y)=2[3]_y$. Their gains sum to

\[
\begin{aligned}
 \Delta(Q_2H_2)(2)+\Delta(Q_3H_3)(2)
 &=[y^2]\,2(1-y^3)\big((1+y)Q_2+Q_3\big)\\
 &=2\left(\binom33+\binom55\right)
 =\binom32+\binom30\\
 &=[y^2](1+y)^3(1+y^2)=[y^2]D_3(y).
\end{aligned}
\]

The shifted degree-one term of $Q_2$ and the degree-two term of $Q_3$ are both needed. The factor $y^3$ cannot contribute. The $i=1$ gain is nonnegative. This proves (1) also for $n=6$, hence for $n=7$.

The induction is complete. For $1\le k\le c_n$, symmetry gives $\Delta B_n(2c_n-k+1)=-\Delta B_n(k)$. Thus (1) covers every adjacent comparison in the full sequence, with ties allowed. \hfill$\square$

\smallskip
{\small
\textbf{AI disclosure.} Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument and drafted the manuscript. No human verification of the proof is claimed.

\heading{References}
\setlength{\parskip}{2pt}
\entry{BBFM}{Cristina Ballantine, George Beck, Brooke Feigon and Kathrin Maurischat, \emph{Reciprocals of subsum polynomials}, \href{https://arxiv.org/abs/2605.10512v2}{arXiv:2605.10512v2} (2026).}
\entry{COZ}{Evan Chen, Ken Ono and Jujian Zhang, \emph{Reciprocals of partition polynomials}, \href{https://arxiv.org/abs/2605.21718v2}{arXiv:2605.21718v2} (2026).}
\entry{Ek}{Bryan Ek, \emph{$q$-Binomials and related symmetric unimodal polynomials}, \href{https://sites.math.rutgers.edu/~bte14/Articles/Gnk/Gnk.pdf\#page=4}{Propositions 7--9, p. 4} (2018).}
\entry{SWZ}{Hua Sun, Yi Wang and Hai-Xia Zhang, \emph{Polynomials with palindromic and unimodal coefficients}, \href{https://arxiv.org/abs/1601.05629v1}{arXiv:1601.05629v1} (2016).}
}
\end{document}